\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sharp reciprocal antichain bounds for Collatz first-entry trees},
 pdfauthor={Christopher D. Long},pdfkeywords={Collatz map, inverse trees, antichains, logarithmic density}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dens}{\operatorname{dens}_{\log}}
\newcommand{\hit}{\mathcal T}
\newcommand{\Rec}{\operatorname{cap}}
\newcommand{\eps}{\varepsilon}
\newcommand{\bh}{\mathcal H}
\newcommand{\pmi}{P_{\mathrm{root}}}
\newcommand{\purl}[2]{\href{https://github.com/plasma-ai/collatz/blob/e501190a82635e166e47e06e713026508bd8f32d/#1}{#2}}
\newcommand{\rs}[2]{\href{https://rstation.ai/problems/collatz/papers/#1}{#2}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{Sharp reciprocal antichain bounds\\for Collatz first-entry trees}
\author{Christopher D. Long}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
Stop each shortcut Collatz orbit at its first visit to a fixed finite set. In the tree of starts entering at one specified site, we determine the supremum of the reciprocal sums of finite antichains prime to three, arbitrarily far from the root. It equals the logarithmic density of the tree times \(K/\eta\), where \(K=\tfrac12\log(4/3)\) and \(\eta\) is the infimum of the normalized Syracuse probabilities on ternary unit classes. The same supremum holds using only odd vertices. This recovers the infimum \(\eta/K\) of the scaled visiting densities at nonperiodic targets prime to three. The proof selects a single residue class at several depths. At unrestricted depth we give an exact finite correction and apply it to the forest stopped at the actual orbit minimum. A common first-entry argument for several clocks recovers the shortcut level law of Plasma AI. The growth bound that would exclude divergent orbits remains open.
\end{abstract}

\section{First-entry trees and their reciprocal sums}\label{s:intro}

Let \(T\) be the shortcut Collatz map on positive integers, given by
\[
 T(x)=
 \begin{cases}x/2 & (x\ \text{even}),\\ (3x+1)/2 & (x\ \text{odd}).\end{cases}
\]
Write \(U(x)=(3x+1)/2^{v_2(3x+1)}\) on odd integers. A \emph{unit} means an integer prime to three. All logarithms without a subscript are natural. Write
\[
 \dens D=\lim_{X\to\infty}\frac1{\log X}
              \sum_{\substack{x\le X\\x\in D}}\frac1x
\]
whenever this limit exists.

Fix a nonempty finite \(B\subset\N\) and \(y\in B\). Write \(\tau_B(x)\) for the first time \(T^t x\in B\), with time zero allowed and a miss assigned time infinity. The vertices of \(\hit=\hit(B,y)\) are the starts with first visit to \(B\) at \(y\). Keep the edges of \(T\) up to this visit and delete the edge out of \(y\). The resulting tree has density \(\delta=\dens\hit\). Existence also follows from the level argument below. Put \(d_v=\dens\hit(\{v\},v)\).

An antichain meets each stopped path in at most one vertex. For a vertex set \(D\), put
\[
 \Rec(D)=\sup\left\{\sum_{v\in A}\frac1v:
    A\subset D\text{ a finite antichain of units}\right\}.
\]
Comparability is always tested in the full tree. We call this supremum the capacity. Count the odd steps before the hit by
\[
 N(x)=\#\{0\le i<\tau_B(x):T^i x\text{ is odd}\}\qquad(x\in\hit).
\]

Let \(e_1,e_2,\ldots\) be independent with \(\Prob(e_i=k)=2^{-k}\) for \(k\ge1\), and set
\[
 S_j=\sum_{i=1}^j e_i,\qquad
 \beta_j=\sum_{i=1}^j 3^{i-1}2^{-S_i},\qquad
 p_j(r)=3^j\Prob(\beta_j\equiv r\pmod{3^j}).
\]
The denominators are invertible modulo powers of three. Define
\begin{equation}\label{constants}
 K=\tfrac12\log(4/3),\qquad
 \eta=\inf_{\substack{j\ge1\\3\nmid r}}p_j(r)>0,\qquad L=K/\eta .
\end{equation}
For the uniform lower bound see Valbuena \cite[Corollary 1.2]{envelope} and El Jaouhari \cite{el}. Appendix~\ref{a:floor} gives a derivation.

\begin{theorem}[Sharp bound at large depth]\label{t:main}
For all sufficiently large \(D\) depending on \(B,y\),
\begin{equation}\label{deep}
 \Rec\{x\in\hit:N(x)\ge D,\ x\text{ odd}\}
 =\Rec\{x\in\hit:N(x)\ge D\}= L\delta .
\end{equation}
If \(B=\{y\}\) and \(y\) is nonperiodic, equality holds for every \(D\ge0\). In particular,
\begin{equation}\label{inf}
 \inf_{\substack{3\nmid v\\ v\ \mathrm{nonperiodic}}} v d_v
 =\inf_{\substack{\gcd(v,6)=1\\v\ \mathrm{nonperiodic}}} v d_v
 =\eta/K .
\end{equation}
\end{theorem}

A single level of odd starts with a fixed value of \(N\), restricted to units, has limiting mass \(2K\delta/3\). To improve it, fix a class \(r\bmod 3^m\). Inspect every \(m\)-th level, retaining a vertex in the class only if no previously inspected vertex on its path was retained. The initial cost in mass is a factor \(3^{-m}\). Each intervening block excludes a proportion \(p_m(r)/3^m\) in the limiting calculation. Summing the resulting series replaces \(K\) by \(K/p_m(r)\).

The obstruction near the root has a finite description. Let \(H\) be the union of the paths from \(Tz\) through \(y\), inclusive, for \(z\in B\) with \(Tz\in\hit\). The path stops at its first hit of \(B\). For \(v\in\hit\), let \(E_v\) consist of the starts in \(\hit\) that visit \(v\) by the first hit, and put \(e(v)=\dens E_v\). This event is the first-entry label \(v\) for \(B\cup\{v\}\). In particular \(e(y)=\delta\).

\begin{theorem}[Finite correction]\label{t:correction}
For \(W=\N\) or the set of all positive odd integers,
\begin{equation}\label{correction}
 \Rec(\hit\cap W)=L\delta+
 \max_{\substack{A\subset H\cap W\\A\ \mathrm{antichain\ of\ units}}}
     \sum_{v\in A}\bigl(1/v-L e(v)\bigr).
\end{equation}
The empty antichain is allowed.
\end{theorem}

Finiteness describes the correction for a fixed tree. Determining which paths return to \(B\) can itself be difficult. Section~\ref{s:min} gives the corresponding formula for the forest stopped at the all-time minimum.

\subsection*{Prior work and scope}

For the predecessor-density problem see Wirsching \cite{wir}. Fourier Wren \cite[Corollary 3.6]{floor} bounds the reciprocal weight of any antichain of units for the full orbit relation using disjoint visiting sets and a uniform predecessor bound. That paper also reports finite-depth maxima. Our objective is to attain the density bound inside each tree. The global infimum \eqref{inf} also follows from earlier estimates, as detailed in Appendix~\ref{a:inf}. By \cite{plasma} it is unchanged for natural densities. The minimum weight of a cut meeting every infinite inverse ray is a separate extremal problem studied in \cite{freelan,cuts}. The selections used here need not meet every ray.

Sultanow \cite[\S6.6, Conjecture 2]{sultanow} asked for a Cesàro formula for a cycle. Plasma AI \cite[\emph{First entries by residue class}]{plasma} already gives the ordinary shortcut limit, summable variation and a stronger residue theorem for arbitrary fixed moduli, with natural densities. Its treatment of the backward tree includes reciprocal mass at odd depth and a recurrence retaining both counts. The cycle formula below is an application of that prior level law. Valbuena \cite{val} treats basin densities and canonical traces. Related work includes first-landing estimates \cite{landing}, ternary harmonic moments \cite{weaver} and estimates aggregated over integer targets \cite{lal}.

We give a proof of the needed level estimates for finite sets using a common clock argument. The analytic input is Tao's renewal estimate \cite{tao}. We spell out the deductions from it to isolate the dependence on a fixed target. Sections~\ref{s:sharp} and~\ref{s:min} contain the antichain arguments. No assertion about the absence of divergent orbits is used.

\section{First-entry levels with weighted time}\label{s:levels}

In this section allow odd \(c\ge-1\) with \(3\nmid c\) and replace the odd branch by \((3x+c)/2\), obtaining \(T_c\). Use the corresponding \(\hit(B,y)\). Charge nonnegative integers \(a,b\) for the even and odd steps, respectively, with \(\gcd(a,b)=1\). Let \(C(x)\) be the total charge before first entry, and put
\[
 H_n^f(I)=\sum_{\substack{x\in\hit,\ C(x)=n\\ \log x\in I}}\frac{f(x)}x ,
 \qquad H_n=H_n^1.
\]
Omit \(I\) for the whole line and take negative indices to give zero. If \(f\) is periodic modulo \(3^q\), write \(\bar f\) for its uniform mean on this quotient.

\begin{proposition}[First-entry law]\label{p:law}
The density \(\delta\) exists and
\[
 \sum_{\substack{x\le X\\x\in\hit}}\frac1x=\delta\log X+O_{B,c}(1).
\]
For any fixed \(q\) and bounded \(f\) modulo \(3^q\),
\begin{equation}\label{level}
 \sum_{n\ge0}|H_{n+1}-H_n|<\infty,\qquad
 \sum_{n\ge0}|H_n^f-\bar f H_n|<\infty,\qquad
 H_n\longrightarrow\frac{2K}{a+b}\delta .
\end{equation}
For \((a,b)=(0,1)\) the sum restricted to odd starts satisfies
\begin{equation}\label{odd}
 F_n^f:=\sum_{\substack{x\in\hit,\ N(x)=n\\x\ {\rm odd}}}
               \frac{f(x)}x\ \longrightarrow\ K\bar f\delta .
\end{equation}
Here \(N\) counts odd steps for \(T_c\). The target may contain even integers.
\end{proposition}

The special case \(a=b=1\) of \eqref{level} is contained in \cite{plasma}. We give one argument that also allows zero charge on either branch. Finiteness of each mass is immediate when both charges are positive. For \(b=0\) there are \(n\) halving steps and the odd branch never decreases its input, so \(x\le 2^n y\). For \(a=0\) a path has \(n\) odd steps with arbitrary even runs. Inverting an even run of arbitrary length (including zero) costs \(\sum_{i\ge0}2^{-i}/v=2/v\) at \(v\). The unique possible odd inverse \((2v-c)/3\), when positive and integral, has reciprocal \(O_c(1/v)\). Iteration proves finiteness.

\subsection{Cancellation with a fixed number of ternary digits}

Write \(P_j\) for averaging a measure on a ternary quotient within the fibers modulo \(3^j\), preserving each fiber's mass. The variation norm of a discrete measure is the sum of its absolute masses. For \(q\ge0\), let \(R_{j,s}^{(q)}\) be the subprobability law of \(\beta_j\) modulo \(3^{j+q}\) on \(S_j=s\). The sum-conditioned estimate in \cite{allikvere,joint,wren} gives, for all \(D>0\),
\begin{equation}\label{mix}
 \sum_s\|(1-P_m)R_{j,s}^{(0)}\|_1\ll_D m^{-D}
 \qquad(1\le m\le j).
\end{equation}
Appendix~\ref{a:mix} proves the form we use.

We need \(q\) more digits at the same total. For \(q\ge1\), remove the last summand of \(\beta_{j+1}\) by translation \(\mathcal T\). On the same quotient modulo \(3^{j+q}\),
\[
 Q_s=\mathcal T_{-3^j2^{-s}}R_{j+1,s}^{(q-1)}
     =\sum_{l<s}2^{l-s}R_{j,l}^{(q)},\qquad
 R_{j,s}^{(q)}=2Q_{s+1}-Q_s .
\]
Translation commutes with \(P_j\). Iterating the difference with this projection held fixed costs at most \(3^q\) in \(\ell^1\). By \eqref{mix} at length \(j+q\),
\begin{equation}\label{extra}
 \sum_s\|(1-P_j)R_{j,s}^{(q)}\|_1\ll_{q,D} j^{-D}.
\end{equation}

\begin{lemma}\label{l:cancel}
If \(\bar f=0\) and \(\|f\|_\infty\le1\), then for \(A\ge1\)
\begin{equation}\label{tails}
 \sum_{n\ge0}\big|H_n^f([A,\infty))\big|\ll_{B,c,q,D} A^{-D}
 \qquad(D>0).
\end{equation}
\end{lemma}

\begin{proof}
Take a large shell \(A\le\log x<2A\), put \(t=\lfloor A/64\rfloor\), and push the signed weights \(f(x)/x\) forward to the pair \((p,T_c^t x)\), where \(p\) is the number of odd steps taken. We first show that the norm of this measure is \(O_{c,q,D}(A^{-D})\).

A parity word of length \(t\) with \(p\) odd letters gives \(z=g x+u\) with \(g=3^p2^{-t}\). Read the word backwards, counting the distances up to and including successive odd letters. Then \(u=c\beta_p\) with these gaps (zero if \(p=0\)). For a moment give each word weight \(2^{-t}\) and take signed input \(f\) times Haar probability on \(\Z_3\). At fixed \(p>0\), the offset measure is the image under multiplication by \(c\) of
\[
 \sum_{s\le t}2^{s-t}R_{p,s}^{(q)} .
\]
Indeed the first \(p\) gaps fix the reversed word through its last odd letter, leaving only zeros. On \(\Z/3^{p+q}\Z\) this measure is convolved with the image of the signed input under multiplication by \(g\). The latter is supported on \(3^p\Z_3\), has norm at most one and mass zero. It annihilates the \(P_p\) part of the offset measure. Multiplication by \(c\) permutes the classes and respects the fibers. For \(p\ge t/3\) sum \eqref{extra} over \(p\), increasing the exponent. The remaining word probability is exponentially small by the binomial tail. Thus the sum over \(p\) of the Haar \(L^1\) norms of the output densities is \(O_{q,D}(t^{-D})\).

For the integer comparison, each word has inverse \(x=(z-u)/g\) on exactly one class \(z\equiv u\bmod 3^p\) in the range under consideration. Inverting an odd step requires \(2z\equiv c\bmod 3\) and then automatically produces an odd integer. Inverting an even step doubles. Successive inversion gives the asserted class. Every suffix offset is \(O_c((3/2)^t)\). Thus for large \(A\) these inverses are positive also on the shifted interval \(g[e^A,e^{2A})\), since its lower end is at least \(Y=e^A2^{-t}\).

For each word replace the actual interval by this shifted one and \(g/(z-u)\) by \(g/z\). The two endpoint strips contain \(O_c(1+(3/2)^t)\) integers, and the interior error is bounded by summing \(O_c(g(3/2)^t/z^2)\) for \(z\ge Y/2\). The combined error over \(2^t\) words is exponentially small in \(A\). At fixed \(p\) the coefficient of \(1/z\) left on the common interval is exactly the Haar output density above, evaluated at \(z\), since \(2^{-t}3^p=g\). Its period \(3^{p+q}\) is smaller than \(Y\) for large \(A\). On each octave the harmonic sum of its absolute value is bounded by a constant times its Haar \(L^1\) norm by counting periods. The \(O(A)\) octaves cost one power of \(A\), proving the norm estimate.

All \(t\) initial steps stay above \(\max B\) since each step is at least a halving. The pair \((p,z)\) determines the accumulated charge \(a(t-p)+bp\) and the entire residual hitting problem. Different final charges for the specified label give disjoint tests of this pair. Their absolute masses therefore sum to at most the norm just bounded. Sum over shells starting at \(2^i A\), \(i\ge0\). Any bounded initial interval contributes only finitely many starts.
\end{proof}

\subsection{A boundary identity}

Put \(h_n(A)=H_n([A,\infty))\) and \(\bh(I)=\sum_{n\ge0}H_n(I)\). For large \(A\), a start above the cutoff cannot already be in \(B\). One inverse step gives
\begin{equation}\label{renew}
 h_n(A)=\tfrac12 h_{n-a}(A-\log2)+
         \tfrac12 h_{n-b}(A+\log(3/2))+\epsilon_n(A),
 \qquad \sum_{n\ge0}|\epsilon_n(A)|\ll_D A^{-D}.
\end{equation}
Constants may depend on the fixed map and target. The even inverse is exact. For the odd inverse use \(1/x=3/(2z-c)\) on \(2z\equiv c\bmod3\). Replacing this weight by \(3/(2z)\) and the lower endpoint by \(3e^A/2\) costs \(O_c(e^{-A})\) summed over all \(n\), since each eligible \(z\) occurs once. Subtract the mean \(1/3\) from the class indicator and use Lemma~\ref{l:cancel}.

Use oriented interval sums, so \(\bh([u,v))=-\bh([v,u))\) for \(u>v\). Move the two terms on the right of \eqref{renew} to the left with cutoff \(A\) in place of their shifted cutoffs. The resulting right side \(r_n(A)\) is absolutely summable in \(n\), since the two difference windows contain finitely many sites. With \(S\) denoting the backward shift in \(n\), we have
\[
 (1-S)P(S)h=r,\qquad
 P(z)=\frac{1-(z^a+z^b)/2}{1-z},\qquad P(1)=(a+b)/2 .
\]
The polynomial \(P\) has no zeros in the closed unit disk. Indeed \(z^a+z^b=2\) there forces \(z^a=z^b=1\) and hence \(z=1\), a simple zero of the numerator. This also covers a zero charge. The Taylor coefficients of \(1/P\) are absolutely summable, so \((1-S)h\) is absolutely summable by convolution, with sequences extended by zero to negative indices. The starts below \(e^A\) affect finitely many indices. Thus \(H_n\) has finite variation and a limit \(M\), also the limit of \(h_n(A)\).

Summing the differences gives
\begin{equation}\label{boundary}
 \tfrac{a+b}{2}M
  =\tfrac12\bh([A-\log2,A))-\tfrac12\bh([A,A+\log(3/2)))
       +O_D(A^{-D}).
\end{equation}
Integrate from a fixed large \(A_0\) to \(R\) with \(D=2\). Each interior site contributes its weight times \(K\). The endpoint error is bounded since unit log intervals have bounded harmonic mass. Therefore
\[
 \tfrac{a+b}{2}MR=K\bh([0,R))+O(1).
\]
This proves the density statement and the limit in \eqref{level}. The density discrepancy can be taken to depend only on \(B,c\) by using \(a=b=1\). Lemma~\ref{l:cancel} applied to \(f-\bar f\), together with the finitely many small sites, proves the second assertion of \eqref{level}. For the odd clock, an even start \(2w\notin B\) has the same label and charge as \(w\). Thus for all sufficiently large \(n\),
\[
 F_n^f=H_n^f-\tfrac12 H_n^{f(2\,\cdot)}.
\]
The exceptions \(2w\in B\) are finite and doubling preserves the ternary mean. This proves \eqref{odd} and completes Proposition~\ref{p:law}.

\begin{corollary}[Cycle formula, cf.\ \cite{plasma}]\label{c:cycle}
For a cycle \(\mathcal C\) of \(T_c\), the level masses of \cite[Conjecture 2]{sultanow} have finite variation and
\[
 M_d(\mathcal C)\longrightarrow
             \tfrac13\log(4/3)\,\dens\{x:\text{the orbit reaches }\mathcal C\}.
\]
\end{corollary}
\begin{proof}
Sum \eqref{level} over the labels in \(B=\mathcal C\), taking \(a=b=1\) and \(f=\one_{3\nmid x}\), of mean \(2/3\). The external level \(d\) there has first-hit time \(d+1\) here. A multiple of three has only multiples of three as predecessors, so pruning these branches removes no unit. The cutoff \(x\ge c/2\) on the starts affects only finitely many levels. The summable residue error has finite variation.
\end{proof}

\section{Attaining the reciprocal bound}\label{s:sharp}

Return to \(c=1\). We first establish the density bound and then construct antichains that approach it.

\begin{lemma}\label{l:upper}
For every nonperiodic unit \(v\), even or odd,
\begin{equation}\label{pbound}
                    1/v\le L d_v .
\end{equation}
For a fixed first-entry tree, every \(v\in\hit\setminus H\) is nonperiodic and \(e(v)=d_v\).
\end{lemma}
\begin{proof}
For a word \(e_1,\ldots,e_j\) in backwards order, start at \(v\) and apply \(z\mapsto (2^{e_i}z-1)/3\) in order. All inverses are integral precisely when \(v\equiv\beta_j\bmod 3^j\), by successive reduction. The inverse at each step is odd and positive when integral. Its forward path uses one odd step followed by \(e_i-1\) even steps. The first inversion can start at an even \(v\), since the path ends there. All intermediate inverse endpoints are odd. Thus the resulting odd starts are exactly the paths with \(j\) odd steps ending at \(v\), each counted once since \(v\) cannot recur. Writing \(v=3^j2^{-S_j}x+\beta_j\) gives
\[
 \eta\le p_j(v)=
 \sum_{\text{legal words}}3^j2^{-S_j}
 \le v\sum_{\substack{x\in\hit(\{v\},v),\ x\ {\rm odd}\\N(x)=j}}\frac1x .
\]
Apply \eqref{odd} and let \(j\) tend to infinity.

If a visitor to \(v\) met \(B\) strictly before reaching \(v\), take its last such site \(z\) before that visit. The path from \(Tz\) to the next \(B\) ends at \(y\) and contains \(v\). Thus \(v\in H\). A periodic vertex in the tree is also on such a path, by going once around its cycle through \(y\). This proves the remaining assertions.
\end{proof}

\begin{lemma}[Several depths]\label{l:several}
For every \(D\ge0\), \(m\ge1\) and unit class \(r\bmod 3^m\),
\begin{equation}\label{block}
 \Rec\{x\in\hit:N(x)\ge D,\ x\ {\rm odd},\ x\equiv r\bmod3^m\}
 \ \ge\ K\delta/p_m(r).
\end{equation}
\end{lemma}

\begin{proof}
Fix \(J\ge0\). At each odd-start level \(N(x)=n+jm\), \(0\le j\le J\), \(n\ge\max(D,1)\), select precisely the vertices satisfying
\begin{equation}\label{select}
 x\equiv r\pmod{3^m},\qquad
 U^{im}x\not\equiv r\pmod{3^m}\quad(1\le i\le j).
\end{equation}
These iterates occur before entry, since at least \(n\) odd steps remain. The selection is an antichain. Indeed two comparable odd vertices at different selected levels would violate the exclusion at the deeper one, and distinct comparable odd vertices cannot have equal \(N\).

We compute the selected mass for fixed \(j\). Put \(l=jm\). Prescribe the first \(l\) forward exponents \(\mathbf k=(k_1,\ldots,k_l)\) of \(U\), with total \(s\), and a starting class \(w\bmod3^m\). Write \(z=U^l x=g x+u\), \(g=3^l2^{-s}\). Odd endpoints \(z\) for this word and class form one class modulo \(3^{l+m}\), up to a finite initial segment. Indeed \(z\equiv u+gw\bmod 3^{l+m}\) is exactly the condition for the inverse to be integral with the required starting residue. Inverse steps from odd endpoints ensure the prescribed valuations. For the empty word take \(z=x\).

We can sum over odd \(z\in\hit\) with \(N(z)=n\) in this class. For the fixed word, a prior hit of \(B\) in its prefix permits only finitely many \(x\), since each prefix is an injective affine map. Such exceptions disappear as \(n\) increases. Also \(1/x=g/z+O_{\mathbf k}(z^{-2})\), and the least possible \(z\) tends to infinity, in the sense that every fixed finite interval is eventually empty. By \eqref{odd}, the mass for the prescribed pair \((w,\mathbf k)\) tends to
\begin{equation}\label{wordmass}
        g\,3^{-(l+m)} K\delta= 3^{-m}2^{-s}K\delta .
\end{equation}
This passage from individual words to an arbitrary collection of words is valid even with unbounded exponents. The masses are nonnegative, their sum over all pairs tends to \(K\delta\) by \eqref{odd}, and the limits in \eqref{wordmass} sum to the same number. Exhaustion by finite sets bounds the remaining mass.

Consequently the limiting calculation uses a uniform starting residue independent of \(l\) geometric gaps. After each block of \(m\) odd steps the input term vanishes modulo \(3^m\). The endpoint residue depends only on that block and has the law of \(\beta_m\bmod3^m\) by reversal. The \(j\) tests after the initial one are therefore independent in this calculation. The mass selected at \(n+jm\) tends to
\[
        K\delta\,3^{-m}\bigl(1-p_m(r)/3^m\bigr)^j .
\]
For each \(n,J\) finite subsets approximate the sum over the selected levels. Let \(n\to\infty\) first and then \(J\to\infty\). The geometric sum gives \eqref{block}.
\end{proof}

\paragraph{Example.}
Already \(r=7\bmod9\) illustrates the gain. Here \(p_1(1)=1,\ p_1(2)=2\). The legal first inverse exponents at \(7\) are even, and \(2,4,6\) give predecessor residues \(0,1,2\bmod3\), repeating with period six. Thus
\[
 p_2(7)=\frac{3(2^{-4}+2\cdot2^{-6})}{1-2^{-6}}=\frac27.
\]
The supremum using this class alone is at least \(7K\delta/2\), a factor \(21/4\) times the limiting weight of one odd level restricted to all units.

\begin{proof}[Proof of Theorem~\ref{t:main}]
Take the supremum in \eqref{block} over \(m,r\). For the reverse bound choose \(D\) above the largest \(N\) on \(H\), with no restriction if \(H\) is empty. For every finite antichain \(A\) outside \(H\), the events \(E_v\) are disjoint subsets of \(\hit\). Lemma~\ref{l:upper} gives
\[
             \sum_{v\in A}\frac1v\le L\sum_{v\in A}e(v)\le L\delta
\]
for unit vertices. A nonperiodic singleton target has \(H=\varnothing\).

For \eqref{inf} the lower bounds follow from \eqref{pbound}. In fact, in any such tree of positive density, arbitrarily deep odd units satisfy \(v d_v<1/L+\eps\) for each \(\eps>0\). Otherwise, beyond \(H\), disjointness would bound all sufficiently deep odd antichains by \(\delta/(1/L+\eps)<L\delta\). For a concrete tree take the nonperiodic target \(5\), whose orbit reaches \(1\) and whose visiting density is positive by \eqref{pbound}. This proves both infima.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:correction}]
For any admissible antichain separate its part \(A\) in \(H\). The remaining part has weight at most \(L(\delta-\sum_{v\in A}e(v))\) by Lemma~\ref{l:upper} and disjointness. Conversely choose a maximizing \(A\) in \eqref{correction}. If \(y\in A\) then \(A=\{y\}\) attains the formula. Otherwise the tree with target set \(B\cup A\) and label \(y\) has density \(\delta-\sum_{v\in A}e(v)\). Its paths avoid \(A\). At \(N\) larger than every \(N(v)\) for \(v\in A\), no selected vertex can lie on the path from a member of \(A\) to \(y\), since \(N\) never increases on such a path. Apply Theorem~\ref{t:main} to this new tree and adjoin \(A\) to the resulting odd antichains.
\end{proof}

The proof of Theorem~\ref{t:correction} works with any finite set in place of \(H\) that contains every eligible vertex where nonperiodicity or \(e(v)=d_v\) fails. This observation will shorten the correction for minima.

\section{The forest stopped at the minimum}\label{s:min}

Write \(m(x)=\min_{t\ge0}T^t x\). This minimum exists by well ordering and is odd, since every even site is followed by a smaller one. Put \(V=\{v\ge1:\gcd(v,6)=1\}\). In \(V\) keep the edge \(v\to U(v)\) precisely if \(m(v)<v\). Each path stops at its first minimum. The roots are the \(b\in V\) with \(m(b)=b\). For a root \(b\), put
\[
 u_b=\dens\{x:m(x)=b\},\qquad
 M(X)=\sum_{b\le X}b u_b,\qquad R(X)=\sum_{b\le X}1 ,
\]
where both sums are over roots. The tree at \(b\) consists of the odd units of \(\hit([1,b]\cap\N,b)\), and its full integer label has density \(u_b\). Indeed a first visit to \([1,b]\) at \(b\) forces minimum \(b\) since \(m(b)=b\). Conversely minimum \(b\) gives that label. Comparability on the odd vertices agrees with the stopped shortcut relation. We continue to write \(e(v)\) for the density of starts visiting \(v\) by their first \(b\) with minimum \(b\).

For a nonperiodic root \(h\), let \(\sigma(h)=m(U(h))\). This is a root strictly larger than \(h\), since equality would entail a return. For each root \(b\), define \(H_b\) to contain the following odd sites.
\begin{itemize}
\item the cycle of \(b\) under \(U\), if it is periodic,
\item the paths from \(U(h)\) through the first \(b\), for all \(h\) with \(\sigma(h)=b\).
\end{itemize}
Set
\[
 \Delta_b=\max_{A\subset H_b\ {\rm antichain}}
                  \sum_{v\in A}(1/v-L e(v)).
\]
Let \(P(X)\) be the maximum of \(\sum_{v\in A}m(v)/v\) over antichains in \(V\cap[1,X]\), using full stopped paths even when they leave this interval. Let \(\pmi(X)\) be the supremum over finite antichains with \(m(v)\le X\) and no size restriction on \(v\).

The first restriction, \(v\le X\), gives a finite optimization. The second, \(m(v)\le X\), permits the use of arbitrarily deep vertices in each of finitely many trees. For this second problem, requiring in addition at least \(D\) odd steps to the minimum gives exactly \(L M(X)\) for all sufficiently large \(D\) at fixed \(X\), by Theorem~\ref{t:main}. We now give the answer when the depth restriction is removed.

\begin{theorem}\label{t:min}
For every root \(b\) and \(X\ge1\),
\begin{align}
 u_b&=d_b-\sum_{\sigma(h)=b}d_h, \label{balance}\\
 \pmi(X)&=L M(X)+\sum_{b\le X} b\Delta_b .\label{formula}
\end{align}
In particular,
\begin{equation}\label{global}
 \max\{P(X),L M(X)\}\le \pmi(X)
 \le \min\{L M(X)+R(X),\, (336/25)L M(X)\}.
\end{equation}
If periodic vertices are excluded from the selection, the upper bound \((63/5)L M(X)\) suffices.
\end{theorem}

\begin{proof}
After the initial odd part, every odd site is a unit. Starts whose initial odd part is a multiple of three below \(b\) lie on finitely many dyadic rays, of logarithmic density zero. We may disregard them in density identities.

Among visitors to \(b\) with smaller minimum take the last odd site \(h<b\) before the first \(b\). All subsequent odd sites are at least \(b\), so \(h\) is a nonperiodic root with \(\sigma(h)=b\). Conversely visitors to each such \(h\) have this same last low site. They cannot have visited \(b\) earlier. This finite disjoint decomposition proves \eqref{balance}.

Every periodic \(v\) in the tree of \(b\) lies on its cycle. For nonperiodic \(v\), a prior visit to \(b\) would force \(v\) to recur. A prior smaller odd site gives a last such \(h\) as above, with \(v\) on the path from \(U(h)\) to \(b\). A smaller even site would also lead to a smaller odd site before \(v\). Hence \(e(v)=d_v\) outside \(H_b\). Apply the proof of Theorem~\ref{t:correction} to the odd vertices, multiply by \(b\), and sum over the finitely many roots through \(X\). Different trees are incomparable, proving \eqref{formula}.

To bound the correction, charge each selected nonperiodic vertex of \(H_b\) to one of its paths indexed by \(h\). A path is a chain, and each \(h\) has only one successor root. The periodic vertices of each tree also form a chain, so at most one can be selected and charged to its periodic root. These distinct roots each pay at most \(b/v\le1\). This proves the first upper bound. The lower bounds follow by inclusion and the empty choice.

For the remaining upper bound fix a vertex \(v\) with minimum \(b\). Consider paths in \(V\)
\begin{equation}\label{longest}
 h=x_0\to x_1\to\cdots\to x_j=v,\qquad
 j\ge1,\quad h\le b,\quad x_i>b\quad(0<i<j),
\end{equation}
using the full odd map. If none exists, \(v\) is nonperiodic and \(e(v)=d_v\), by the preceding description, so \eqref{pbound} suffices. Otherwise take one of greatest length. There are finitely many possible starts, and a second visit to \(v\) from a given start would require a cycle through \(b\), violating the strict interior condition. For \(h=v=b\) the first positive return is allowed.

We have \(b\le U(h)\le(3h+1)/2\). For \(s\ge1\) put
\[
 z_s=4^s h+(4^s-1)/3 .
\]
These odd sites exceed \(b\) and share the successor \(U(h)\), since \(3z_s+1=4^s(3h+1)\). Use only the \(z_s\) prime to three. No such \(z_s\) can have an odd unit ancestor at most \(b\). Taking the last such ancestor before \(z_s\) and continuing through \(U(h)\) to \(v\) would lengthen \eqref{longest}. In particular none is periodic, since its cycle would contain \(b\). Their visiting sets are pairwise disjoint, as a path between distinct sites with a common successor would make the latter site periodic. Up to the negligible initial odd parts, these visitors all belong to \(E_v\).

Apply \eqref{pbound} to finite subfamilies and take the supremum. Since \(z_s\equiv h+s\bmod3\), at least the weight of the two latest indices in each block of three is available. Thus
\[
 L e(v)\ge\sum_{\substack{s\ge1\\3\nmid z_s}}\frac1{z_s}
 \ge \frac{1}{h+1/3}\frac{4^{-2}+4^{-3}}{1-4^{-3}}
 =\frac{5}{63(h+1/3)} .
\]
If \(v\) is nonperiodic then \(h<b\), so the last expression is at least \(5/(63v)\). For \(b\ge5\), \(h+1/3\le16v/15\), giving \(25/(336v)\) even in the periodic case. The only periodic choice for \(b=1\) is \(v=1\), where the visitor set of \(5\) already gives \(L e(1)\ge1/5\). Multiply by \(b\) and sum using the disjoint \(E_v\) within each tree. This proves \eqref{global}.
\end{proof}

For example, \(H_1=\{1\}\), \(e(1)=u_1=d_1\), and \eqref{formula} gives
\(\pmi(1)=\max\{1,Ld_1\}\). This comparison allows the root itself as a selection and assumes no value for \(d_1\).

\begin{corollary}\label{c:escape}
If a positive orbit is unbounded, then
\[
 \liminf_{X\to\infty}\frac{M(X)}{\log X}
       \ \ge\ \frac{25}{336 L\log(3/2)} .
\]
\end{corollary}
\begin{proof}
An unbounded orbit cannot repeat and therefore tends to infinity. After discarding the initial odd part, take the minimum of the remaining odd orbit and repeat after deleting through that minimum. These successive minima \(b_i\) are strictly increasing unit roots with
\(b_{i+1}+1\le U(b_i)+1\le(3/2)(b_i+1)\).
Consequently \(R(X)\ge\log X/\log(3/2)-O(1)\). All roots through \(X\) form an antichain of weight \(R(X)\). Apply \eqref{global}.
\end{proof}

The first-landing bound in \cite[Theorem 14]{landing}, under its stated inputs, also gives a uniform lower bound on \(b u_b\) at roots. Banthia \cite[\emph{The cost of a runaway}]{banthia} uses successive minima on dyadic scales to give a related criterion for finite-time averages over odd starts in a growing interval. Here \(M(X)\) instead truncates the value of the all-time minimum and sums its fixed-label densities. The point of \eqref{formula} is the sharp contribution from vertices arbitrarily far from the minimum and the exact correction at finite depth. We have no proof of \(\liminf M(X)/\log X=0\). In particular, the limits for fixed targets in Section~\ref{s:levels} give no uniform deadline as \(X\) grows.

\appendix
\section{Joint mixing with the total retained}\label{a:mix}

We give details of \eqref{mix} following the sum-conditioned approach of Allikvere \cite{allikvere} and the joint formulations \cite[Theorem 1]{joint}, \cite[Proposition 3]{wren}. We use a direct count of prefix collisions. Here and below all norms of functions on finite groups use normalized counting measure, while the norm of a measure is its total variation.

For a primitive additive character \(\chi\) modulo \(3^h\) and any \(|w|\le1\),
\begin{equation}\label{prim}
             |\E w(S_h)\chi(\beta_h)|\ll_A h^{-A}\qquad(A>0).
\end{equation}
Indeed condition on the pair sums \(b_i=e_{2i-1}+e_{2i}\) and the final singleton if present. This fixes \(w(S_h)\). The splits within pairs are conditionally independent, and pair \(i\) contributes
\[
     3^{2i-2}2^{-(b_1+\cdots+b_i)}(2^{e_{2i}}+3)
\]
to the offset. At \(b_i=3\) the two multipliers \(5,7\) have equal probabilities. The modulus of the corresponding average is at most \(\exp(-\eps^3)\) on Tao's white points for a fixed sufficiently small \(\eps\), by \cite[Lemma 7.2]{tao}. All other factors have modulus at most one. Averaging the product bound gives \eqref{prim} by \cite[Proposition 7.3, equation (7.10)]{tao}. The singleton contributes only a phase. For a longer word the same bound at conductor \(3^h\) follows by averaging the weight over the independent gaps after \(h\).

Write \(n\) for the length in \eqref{mix} and first assume \(m\ge0.9n\). Set \(\lambda=\log_2 3\). Stop at the first \(k\) with \(S_k\ge\lambda n\). The events \(k>0.85n\) and \(S_n>4n\) have exponentially small probability by the geometric moment generating function. Retain only prefixes with real \(\beta_k\le n^B\), at cost at most \(n^{1-B}/3\) on \(k\le n\), since \(\beta_k\le\beta_n\) and \(\E\beta_n=n/3\). Choose \(B\) large relative to the desired exponent. Impose the terminal cutoff by summing over allowed final totals, keeping the prefix independent of the tail.

For fixed \(k,l=S_k\), let \(\mu\) denote the subprobability measure of this retained prefix offset modulo \(3^n\). Each word has probability \(2^{-l}\). The integers \(2^l\beta_k\) are distinct at fixed \(k,l\). For \(k>1\), subtract \(3^{k-1}\) and read the two-adic valuation to recover the last gap. Divide by the corresponding power of two and repeat, recovering the first gap from \(l\). Each residue has at most \(1+n^B2^l/3^n\) representatives. Thus
\[
         3^n\sum_x\mu(\{x\})^2
           \le 3^n\max_x\mu(\{x\})\le 1+n^B .
\]
On a fixed final total \(s\le4n\), convolve \(\mu\) with the sublaw of \(3^k2^{-l}\beta'_{n-k}\) on \(S'_{n-k}=s-l\), where primes denote an independent copy. Frequencies removed by \(P_m\) have conductor \(3^a\) with \(a>m\). Their tail factor is \(O_A(n^{-A})\) by \eqref{prim}, since \(a-k\ge0.05n\). Parseval and Cauchy--Schwarz bound the \(\ell^1\) oscillation of this convolution by \(O_A((1+n^B)^{1/2}n^{-A})\). There are \(O(n^3)\) triples \(k,l,s\). Take \(A\) sufficiently large.

Finally telescope the projections from \(n\) down to \(m\). At precision \(j\) the projected joint law is that of \((\beta_j\bmod3^j,S_j+S'_{n-j})\), lifted uniformly in the remaining digits. Adding the independent total is a contraction. The step from \(j\) to \(j-1\) therefore costs \(O_A(j^{-A})\) by the preceding case for \(j\ge10\). Summing with a larger exponent proves \eqref{mix}.

\section{The positive lower bound on unit classes}\label{a:floor}

We give the marginal version of the selected-block argument of El Jaouhari \cite{el}. See also the stronger estimate with a prescribed central total in \cite[Theorem 2]{floor}. Set \(p_0=1\) and view \(p_n\) as functions on \(\Z_3\) with Haar probability. For \(I_e(y)=(2^e y-1)/3\), let
\[
 \mathcal L f(y)=\sum_{e\ge1:\ I_e(y)\in\Z_3}(3/2^e) f(I_e(y)).
\]
The recursion \(p_{n+1}=\mathcal L p_n\) follows by separating the first gap. This positive operator preserves the integral by change of variables. Also \(P_m p_n=p_m\) for \(n\ge m\) by reduction, so \eqref{mix} gives
\(\|p_n-p_m\|_1\ll_A m^{-A}\) for \(n\ge m\ge1\).

Keep a word of length \(i\) if
\[
             |S_j-2j|\le j/10+B\qquad(1\le j\le i).
\]
Fix \(B\) so large that survival forever has probability at least \(1/2\), possible by the strong law. Let \(\mathcal K_i\) be \(\mathcal L^i\) restricted to these words, in the order of inverse steps. The integral of \(\mathcal K_i f\) equals the probability of survival through \(i\) times the integral of \(f\). We claim that for \(f\) constant modulo \(3^q\), \(q\le i/8\),
\begin{equation}\label{smooth}
             \|\mathcal K_i f\|_\infty\ll_B(1+i)\|f\|_1 .
\end{equation}
Fix the total \(S_i\) and write \(t=S_i-\lambda i\ge(1.9-\lambda)i-B\). The real offsets \(\beta_i\) are bounded in terms of \(B\), by the lower bounds on all prefix totals. For an integer representative of \(y\bmod3^{i+q}\), the legal endpoints \(2^t(y-\beta_i)\) are distinct integers in an interval of length \(O_B(2^t)\), by the numerator decoding in Appendix~\ref{a:mix}. Since \(3^q\ll_B2^t\), summing with the common weight \(2^{-t}\) costs \(O_B(\|f\|_1)\) by counting periods. There are \(O_B(1+i)\) totals, proving \eqref{smooth}.

Let \(k_i=\lfloor i/32\rfloor\) and \(G_i=\mathcal K_i p_{k_i}\). We show
\(\|G_{i+1}-G_i\|_\infty\ll_{A,B}i^{-A}\).
In \(G_i\) first replace \(p_{k_i}\) by \(p_{1+k_{i+1}}\). For large \(i\) the cost has this bound by \eqref{smooth} and the \(L^1\) estimate with a larger exponent. The recursion leaves only the loss from failure at step \(i+1\). Put \(h=\lfloor i/32\rfloor\). Survival through \(i-h\) and failure at \(i+1\) force the last \(h+1\) gaps to have sum differing from \(2(h+1)\) by more than \((h+1)/10\). Let \(\mathcal D\) be \(\mathcal L^{h+1}\) restricted only by that deviation. The loss is bounded by
\[
                   \mathcal K_{i-h}(\mathcal D p_{k_{i+1}}).
\]
The inner function has integral \(O(\exp(-c_1 h))\) for some \(c_1>0\) by the geometric large deviation bound. Its precision is at most \(h+1+k_{i+1}\le(i-h)/8\) for large \(i\). Apply \eqref{smooth} to obtain the increment bound.

Thus \(G_i\) converges uniformly to a continuous nonnegative function of integral at least \(1/2\). It is bounded below by a positive number on some cylinder \(a\bmod3^m\). For large \(n\) take maximal \(i\) with \(i+k_i\le n\). Then \(n-i=k_i\) or \(k_i+1\), so positivity, the \(L^1\) estimate and \eqref{smooth} give
\[
             p_n\ge\mathcal K_i p_{n-i}\ge G_i-o(1)
\]
uniformly. For any unit \(y\) some \(1\le e\le2\cdot3^m\) satisfies \(2^e y\equiv 1+3a\bmod3^{m+1}\), since two generates the unit group by \(v_3(4^{3^l}-1)=l+1\). Thus \(I_e(y)\) is in this cylinder. One application of \(\mathcal L\) gives a common positive lower bound on all units for all sufficiently large levels. At every fixed smaller level the finitely many unit classes have positive mass by repeatedly choosing a unit predecessor in the same way. This proves \(\eta>0\).

\section{The global infimum from earlier estimates}\label{a:inf}

Here is another deduction of \eqref{inf}, independent of the antichain construction. In Valbuena's notation \cite[Corollary 1.3]{envelope}, the Cesàro limit of \(p_j(v)\) for a nonperiodic unit is \(K v D_v\), with \(D_v\) a first-hit mean weighted by factors in \([0,1]\). Thus \(\eta\le K v D_v\le K v d_v\).

For the reverse inequality fix a unit class \(r\bmod3^m\). Take \(J=\lfloor(\log_2 Y)/20\rfloor\) and use \cite[(2) and the following asymptotic argument]{lal}. Outside \(o(Y)\) exceptional sites of \([Y,2Y)\), with periodic sites excluded, that estimate gives
\[
        \sum_{\rm remaining}|K v d_v-h_J(v)|=o(Y).
\]
Here \(h_J\ge0\) has period \(3^J\) and converges in Haar \(L^1\) to the stationary density. Its average over odd integers of the fixed class in this interval tends to \(p_m(r)\). Indeed the Haar average on the class has this limit by reduction, and counting full periods of length \(2\cdot3^J=o(Y)\) gives the same limit on the integers by positivity. Dropping the exceptions can only decrease the sum of \(h_J\) and changes the sample size by a vanishing fraction. Hence the infimum of \(K v d_v\) over odd nonperiodic units is at most \(p_m(r)\). Take the infimum over \(m,r\). This argument concerns individual targets. The proof of \eqref{deep} also selects mutually incomparable vertices whose total mass approaches the bound within each tree.

\clearpage
\section*{Acknowledgment of AI assistance}
The author proposed the capacity approach and directed the investigation. OpenAI's ChatGPT developed the proofs, prepared the manuscript and assisted with the literature search and verification.

\end{document}